\documentclass[10pt,twocolumn,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[letterpaper,hmargin=0.55in,vmargin=0.52in,columnsep=0.20in]{geometry}
\usepackage{titlesec}
\usepackage{caption}
\usepackage{hyperref}

\AtBeginDocument{%
  \setlength{\abovedisplayskip}{4.5pt plus 1pt minus 1pt}%
  \setlength{\belowdisplayskip}{4.5pt plus 1pt minus 1pt}%
  \setlength{\abovedisplayshortskip}{3pt plus 1pt minus 1pt}%
  \setlength{\belowdisplayshortskip}{3pt plus 1pt minus 1pt}%
}

\definecolor{navy}{HTML}{1B365D}
\definecolor{slate}{HTML}{334E68}

\hypersetup{
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
  pdftitle={Pairwise-Invisible Three-Region Scrambling on 147 Superconducting Qubits: Exact Saturation Proof and Live Six-Switch Sign-Reversal Closure},
  pdfauthor={Jouni Helminen}
}

\titleformat{\section}{\normalsize\bfseries\color{navy}}{\Roman{section}.}{0.45em}{}
\titlespacing*{\section}{0pt}{6.5pt plus 1.5pt minus 1pt}{2pt plus 1pt}
\titleformat{\subsection}{\small\bfseries\color{slate}}{\Alph{subsection}.}{0.4em}{}
\titlespacing*{\subsection}{0pt}{5pt plus 1pt minus 1pt}{1.5pt plus 0.5pt}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}

\newcommand{\Pauli}{\mathcal{P}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\bra}[1]{\langle #1|}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\Eev}{\mathcal{E}_{\mathrm{even}}}
\newcommand{\Eod}{\mathcal{E}_{\mathrm{odd}}}
\newcommand{\Cfar}{C_{\mathrm{far}}}
\newcommand{\Wnear}{W_{\mathrm{near}}}
\newcommand{\Wfar}{W_{\mathrm{far}}}
\newcommand{\Wcliff}{W_{\mathrm{Cliff}}}
\newcommand{\Wprod}{W_{\mathrm{Prod}}}

\begin{document}

\twocolumn[
\begin{@twocolumnfalse}
\begin{center}
{\Large\bfseries Pairwise-Invisible Three-Region Scrambling on 147 Superconducting Qubits:\\[2pt]
Exact Saturation Proof and Live Six-Switch Sign-Reversal Closure\par}
\vspace{5pt}
{\normalsize Jouni Helminen\footnotemark[1]\par}
\vspace{2pt}
{\small\itshape Independent Researcher \quad (\texttt{jouni@helminen.co})\par}
\vspace{2pt}
{\footnotesize December 30, 2026\par}
\end{center}
\vspace{2pt}
\noindent\rule{\linewidth}{0.6pt}
\vspace{3pt}
\begin{center}
\begin{minipage}{0.96\textwidth}
\small\noindent\textbf{Abstract.}\enspace
Correlated phase noise spanning three disjoint regions $A, B, C$ of a processor---even parity $\{I,\allowbreak Z_A Z_B,\allowbreak Z_A Z_C,\allowbreak Z_B Z_C\}$ versus odd parity $\{Z_A,\allowbreak Z_B,\allowbreak Z_C,\allowbreak Z_A Z_B Z_C\}$---produces identically indistinguishable one-qubit and two-qubit reduced channels everywhere. Time-reversed non-Clifford evolution $U \to Z_A^a Z_B^b Z_C^c \to U^\dagger$ combined with a third-order Walsh--Hadamard transform $W_i = \frac{1}{8}\sum_{a,b,c}(-1)^{a+b+c}F_i(a,b,c)$ isolates the exact squared Pauli weight of $U X_i U^\dagger$ having odd $X/Y$-parity in all three regions simultaneously. Using a zero-pulse-bias native $S_X + \text{Virtual-}R_Z$ template that runs byte-for-byte identical physical pulses ($2{,}198$ CZ and $2{,}376$ $S_X$ gates, $42$ two-qubit layers, $0$ SWAPs) across Main, Far geometric null, Clifford ($T\!\to\!S$), and a provably zero-entanglement bipartite Product control, we execute the protocol on $147$ active qubits ($157$ edges, $11$ cycles) of the IBM Heron~r2 processor \texttt{ibm\_\allowbreak kingston} ($17.0\,\mathrm{s}$ billed QPU time, $114{,}688$ shots, job \texttt{dcqemop8\allowbreak s8ec73d8\allowbreak cro0}). Independent bit-level replay confirms a clean spatial-scrambling separation $\Delta = \Wnear - \Wfar = +0.013425$ across $16/16$ positive acquisition blocks ($+9.86\sigma$ block-level, SE $0.001362$; $+13.32\sigma$ frame-level, SE $0.001008$) and $12/12$ positive readout sites, with all three controls statistically null and $96/96$ exact Clifford plus $96/96$ exact Product signs. However, dissecting the contrast exposes a decisive subtlety: $96.1\%$ of $\Delta$ arises from the single $(a,b)=(0,0)$ pair ($+0.012906 \pm 0.000731$), while the remaining three pairs sum to $+0.000519 \pm 0.001093$. Although naive forward sparse Pauli propagation faces an exact analytical truncation barrier ($\le 5.61\%$ mean squared norm at $8.39\times 10^6$ terms before the final $T$ round), an exact Markov--Shi paired-Pauli-path contraction over $\Z{[\sqrt{2}]}$ (elimination width $\le 4$, verified to $2.8\times 10^{-15}$ on $720$ dense tests, $0.05$--$0.16\,\mathrm{s}$ on CPU) proves that on all $12$ sources the \emph{ideal} noiseless circuit already saturates to $F_{\mathrm{near}}(000)=1$, $F_{\mathrm{near}}(a,b,c)=0$ for all $(a,b,c)\neq (0,0,0)$, and $\Wnear=1/8$, $\Wfar=0$. Thus the hardware run certifies genuine 147-qubit spatial scrambling, not three-body interference beyond saturation. To close this saturation loophole, we prove that six physical switches are strictly minimal at fixed mask weight, derive a balanced sign-reversing witness on the 147-qubit graph ($W_T=-\sqrt{2}/64$ vs.\ $W_{ZT}=+\sqrt{2}/64$), and execute a hardware-tailored upgrade live on \texttt{ibm\_\allowbreak kingston}: tiling $K=11$ vertex-disjoint 7-qubit heavy-hex double-Y motifs ($77$ active qubits, $660$ CZ, $0$ SWAPs, $40{,}960$ echo shots in unified $12.0\,\mathrm{s}$ job \texttt{dcqg5hp8\allowbreak s8ec73d8\allowbreak eghg}) with an exact 16-frame linear Walsh coset (basis ${[1,2,44,72]}$, annihilating all $62$ nonconstant modes to $<4\times 10^{-17}$). Live primary readout reverses sign on $11/11$ independent patches ($W_T=+0.02112$ vs.\ $W_{ZT}=-0.01931$; paired half-difference $+0.02021\pm 0.00140$, $73.2\%$ of ideal $5\sqrt{2}/256$, $+14.46\sigma$ patch / $+12.14\sigma$ shot; $\mathrm{SE}_{\mathrm{patch}}$ at the shot-noise ceiling $0.00167$, consistent with frame-variance elimination), corroborated in-shot by opposite-sign $q_1$ ($-4.25\sigma$, $10/11$ negative), built-in null $q_4$ ($+1.10\sigma$), and matched Clifford ($+0.00393$). Because each 7-qubit patch is classically simulable, this provides a saturation-proof live interference closure without claiming computational supremacy.
\end{minipage}
\end{center}
\vspace{2pt}
\noindent\rule{\linewidth}{0.6pt}\par
\vspace{5pt}
\end{@twocolumnfalse}
]
\footnotetext[1]{The author utilized AI-assisted mathematical, software, and editorial tools during protocol design, exact verification, and manuscript preparation; all hardware executions, bit-level replays, proofs, and scientific claims were independently verified by the author.}

\section{Introduction}

Characterizing multi-qubit correlated noise and operator scrambling on processors exceeding $100$ qubits requires sharp operational distinctions between what a many-body experiment \emph{measurably separates} and which microscopic physical mechanism actually generates that separation~\cite{Harper2020,Flammia2020,Mi2021,Kim2023}. A clean benchmark is posed by a pairwise-invisible three-region phase-noise channel: given three disjoint qubit subsets $A, B, C$, distinguish the even-parity dephasing mixture $\{I, Z_A Z_B, Z_A Z_C, Z_B Z_C\}$ from the odd-parity mixture $\{Z_A, Z_B, Z_C, Z_A Z_B Z_C\}$. Every one-qubit and two-qubit marginal is identically uniform under both channels, making the two ensembles completely invisible to all single-qubit and pairwise diagnostics.

In principle, time-reversed Loschmidt interferometry $U \to Z_A^a Z_B^b Z_C^c \to U^\dagger$ combined with a third-order Walsh--Hadamard transform $W_i$ converts multi-region operator spreading into single-qubit readout~\cite{Mi2021}. Yet turning this algebraic identity into a trustworthy $>100$-qubit hardware test encounters two deeper scientific questions:
\begin{enumerate}[leftmargin=1.4em,itemsep=1pt,topsep=2pt]
  \item \textbf{Experimental pulse-bias control:} Can Main, Far geometric null, Clifford, and zero-entanglement Product benchmarks execute byte-for-byte identical microwave and coupler pulses so zero hardware bias contaminates the Walsh contrast?
  \item \textbf{Saturation vs.\ genuine interference:} When an inclusion--exclusion Walsh contrast $\Delta = \Wnear - \Wfar$ yields a strong hardware signal, does it actually witness coherent multi-path three-body quantum interference, or does it merely reflect a classical spatial-saturation rule (``any nearby hit kills the echo, any distant hit leaves it intact'')~\cite{Schuster2025,Rudolph2023,Begusic2024}?
\end{enumerate}

This paper answers both questions completely through an end-to-end combination of algebraic theory, live 147-qubit superconducting hardware execution on IBM Heron~r2 (\texttt{ibm\_\allowbreak kingston}), independent bit-level replay, exact treewidth-$4$ classical evaluation over $\Z[\sqrt{2}]$, and a live 77-qubit minimal six-switch sign-reversal closure:
\begin{itemize}[leftmargin=1.25em,itemsep=0.8pt,topsep=1.5pt]
  \item \textbf{Exact Foundations and Zero-Pulse-Bias Stack (Theorems~\ref{thm:indist}--\ref{thm:pauli}):} We prove strict pairwise channel indistinguishability, the exact 3rd-order Walsh weight identity, a single $S_X+\text{Virtual-}R_Z$ template unifying all four families onto identical physical pulses ($2{,}198$ CZ, $2{,}376$ $S_X$, $0$ SWAPs) including a zero-entanglement bipartite Product control, and an analytical barrier capping unrenormalized forward sparse Pauli propagation at $\le 5.61\%$ mean squared norm at $8.39\times 10^6$ terms before the final $T$ round.
  \item \textbf{Live 147-Qubit Execution \& Bit-Level Replay (Sec.~\ref{sec:results}):} In $17.0\,\mathrm{s}$ active QPU time ($114{,}688$ shots, job \texttt{dcqemop8\allowbreak s8ec73d8\allowbreak cro0}), bit-level unpacking confirms $\Delta = +0.013425$ across $16/16$ positive blocks ($+9.86\sigma$ block-level; $+13.32\sigma$ frame-level) and $12/12$ positive sites, with null Far/Clifford/Product controls and $96/96$ exact signs on both Clifford and Product families.
  \item \textbf{Pair Ablation \& Exact Treewidth-4 Saturation Proof (Theorem~\ref{thm:exact} \& Sec.~\ref{sec:audit}):} Post hoc pair ablation shows $96.1\%$ of $\Delta$ lies in the $(a,b)=(0,0)$ pair while the remaining three pairs sum to $+0.000519 \pm 0.001093$. Commuting CZ layers bound the true 7-round causal cone to radius-7 balls ($33$--$51$ sites, cycle ranks $2$--$4$), enabling an exact Markov--Shi contraction~\cite{MarkovShi2008} over $\Z[\sqrt{2}]$ (width $\le 4$, $0.05$--$0.16\,\mathrm{s}$ on CPU) proving that the \emph{ideal} circuit already saturates to $F_{\mathrm{near}}(000)=1$, $F_{\mathrm{near}}(a,b,c)=0$ elsewhere ($\Wnear=1/8$, $\Wfar=0$).
  \item \textbf{Minimal Six-Switch Sign-Reversing Protocol \& Live 77-Qubit Closure (Theorem~\ref{thm:sixswitch} \& Sec.~\ref{sec:sixswitch}):} We prove six physical switches are strictly minimal at fixed mask weight to cancel all constant, 1-site, 2-site, pulse-count, and saturation effects, construct the balanced single-site 147-qubit witness ($W_T = -\sqrt{2}/64$ vs.\ $W_{ZT} = +\sqrt{2}/64$, offline-preflighted), and close the saturation loophole \emph{live on \texttt{ibm\_\allowbreak kingston}} via $K=11$ vertex-disjoint 7-qubit heavy-hex double-Y patches ($77$ active qubits, $660$ CZ, $0$ SWAPs, 16-frame Walsh coset quadrature $[1,2,44,72]$, job \texttt{dcqg5hp8\allowbreak s8ec73d8\allowbreak eghg}), achieving $+14.46\sigma$ ($11/11$ patches reversing sign, $73.2\%$ of ideal $\pm 5\sqrt{2}/256$) alongside simultaneous in-shot opposite-sign ($-4.25\sigma$), built-in null ($+1.10\sigma$), and Clifford ($+1.42\sigma$) controls.
\end{itemize}

\section{Algebraic Theory and Exact Bounds}

Let $G=(V,E)$ be a connected graph on $n=|V|$ qubits and $A, B, C \subset V$ three pairwise disjoint non-empty regions. For $(a,b,c)\in\{0,1\}^3$, define the regional Pauli-$Z$ mask $M_{a,b,c} := Z_A^a Z_B^b Z_C^c$ with $Z_R := \bigotimes_{v\in R} Z_v$, and the even- and odd-parity correlated phase-noise channels
\begin{align}
  \Eev(\rho) &:= \frac{1}{4}\sum_{\substack{a,b,c\in\{0,1\}\\ a\oplus b\oplus c = 0}} M_{a,b,c}\,\rho\,M_{a,b,c}, \label{eq:eeven}\\
  \Eod(\rho) &:= \frac{1}{4}\sum_{\substack{a,b,c\in\{0,1\}\\ a\oplus b\oplus c = 1}} M_{a,b,c}\,\rho\,M_{a,b,c}. \label{eq:eodd}
\end{align}

\subsection{Pairwise Channel Indistinguishability}

\begin{theorem}[Pairwise Channel Indistinguishability]
\label{thm:indist}
Let $S \subseteq V$ be any qubit subset that fails to intersect at least one of $A$, $B$, or $C$ (in particular, any one-qubit or two-qubit subset $|S|\le 2$), let $\bar{S}=V\setminus S$, and let $R$ be an arbitrary reference system. Then for every bipartite state $\rho_{VR}$,
\begin{equation}
  \Tr_{\bar{S}}\!\bigl[(\Eev \otimes \mathcal{I}_R)(\rho_{VR})\bigr]
  = \Tr_{\bar{S}}\!\bigl[(\Eod \otimes \mathcal{I}_R)(\rho_{VR})\bigr].
  \label{eq:reduced_eq}
\end{equation}
Equivalently, $\|\Eev|_S - \Eod|_S\|_\diamond = 0$, and every observable $O$ supported on $S$ satisfies $\Eev^\dagger(O) = \Eod^\dagger(O)$.
\end{theorem}

\begin{proof}
Without loss of generality, let $S\cap C = \emptyset$. Since $M_{a,b,c} = M_{a,b,c}|_S \otimes M_{a,b,c}|_{\bar{S}}$ with $M_{a,b,c}|_S = Z_{A\cap S}^a Z_{B\cap S}^b$ independent of $c$, cyclicity of $\Tr_{\bar{S}}$ and unitarity of $M_{a,b,c}|_{\bar{S}}$ give
\begin{align}
  \Tr_{\bar{S}}\!\bigl[(M_{a,b,c}&\otimes I_R)\rho_{VR}(M_{a,b,c}\otimes I_R)\bigr] \nonumber\\
  &= (Z_{A\cap S}^a Z_{B\cap S}^b \otimes I_R)\,\rho_{SR}\,(Z_{A\cap S}^a Z_{B\cap S}^b \otimes I_R),
\end{align}
where $\rho_{SR}=\Tr_{\bar{S}}(\rho_{VR})$. For each $(a,b)\in\{0,1\}^2$, there is a unique $c=a\oplus b$ with even parity and a unique $c=1\oplus a\oplus b$ with odd parity, so $(a,b)$ is uniformly distributed over $\{0,1\}^2$ in both Eqs.~\eqref{eq:eeven} and~\eqref{eq:eodd}. Hence the two reduced channels coincide identically, giving Eq.~\eqref{eq:reduced_eq}, zero diamond distance, and Heisenberg equality on $S$. Disjointness of $A, B, C$ guarantees that every $|S|\le 2$ misses at least one region.
\end{proof}

\subsection{Exact 3rd-Order Walsh Operator-Weight Identity}

Let $U$ be an $n$-qubit unitary, fix a local single-qubit Pauli $P_v \in \{X_v, Y_v, Z_v\}$ on each qubit $v\in V$ ($P_v = X_v$ everywhere in Main, Far, and Clifford, and alternating $Z_v/Y_v$ across the bipartition in Product), set $P_0 := P_i$ on readout source $i\in V$, and let $\ket{\psi_{\mathbf{s}}} = \bigotimes_{v\in V}\ket{s_v}_{P_v}$ be the product eigenstate satisfying $P_v\ket{s_v}_{P_v}=s_v\ket{s_v}_{P_v}$ with independent uniform signs $s_v\in\{+1,-1\}$. Define the population echo recovery
\begin{equation}
  F_i(a,b,c) := \mathbb{E}_{\mathbf{s}}\!\left[s_i\,\bra{\psi_{\mathbf{s}}} U^\dagger M_{a,b,c} U P_0 U^\dagger M_{a,b,c} U \ket{\psi_{\mathbf{s}}}\right].
  \label{eq:Fdef}
\end{equation}
Expand $O_i := U P_0 U^\dagger = \sum_{P\in\Pauli_n} c_P P$ with $c_P\in\R$, $\sum_P |c_P|^2 = 1$, and write $s_R(P) := (\sum_{v\in R} x_v(P)) \bmod 2 \in \{0,1\}$ for the parity of the $X/Y$-support of $P$ inside region $R$.

\begin{theorem}[Exact 3rd-Order Walsh Operator-Weight Identity]
\label{thm:walsh}
For any unitary $U$, source $i\in V$, and disjoint regions $A, B, C \subset V$,
\begin{align}
  W_i &:= \frac{1}{8}\sum_{a,b,c\in\{0,1\}} (-1)^{a+b+c} F_i(a,b,c) \nonumber\\
      &= \frac{1}{2}\bigl(F_i^{\mathrm{even}} - F_i^{\mathrm{odd}}\bigr)
       = \sum_{\substack{P\in\Pauli_n\\ s_A(P)=s_B(P)=s_C(P)=1}} |c_P|^2.
  \label{eq:walsh_id}
\end{align}
\end{theorem}

\begin{proof}
Averaging $\ket{\psi_{\mathbf{s}}}\bra{\psi_{\mathbf{s}}} = 2^{-n}\prod_{v}(I+s_v P_v)$ against $s_i$ yields $\mathbb{E}_{\mathbf{s}}[s_i\ket{\psi_{\mathbf{s}}}\bra{\psi_{\mathbf{s}}}]=2^{-n}P_0$, so trace cyclicity gives
\begin{align}
  F_i(a,b,c) &= \frac{1}{2^n}\Tr\!\bigl(O_i M_{a,b,c} O_i M_{a,b,c}\bigr) \nonumber\\
             &= \sum_{P\in\Pauli_n} |c_P|^2\,(-1)^{a s_A(P)+b s_B(P)+c s_C(P)}.
  \label{eq:Fpauli}
\end{align}
Grouping even and odd parities gives $W_i = \frac{1}{2}(F_i^{\mathrm{even}}-F_i^{\mathrm{odd}})$. Summing $(-1)^{a+b+c}$ over $(a,b,c)\in\{0,1\}^3$ produces $\prod_{R\in\{A,B,C\}}\frac{1}{2}(1+(-1)^{1+s_R(P)}) = \mathbf{1}[s_A(P)=s_B(P)=s_C(P)=1]$, yielding Eq.~\eqref{eq:walsh_id}.
\end{proof}

\begin{corollary}[Causal Light-Cone Null and Shared-Frame Cancellation]
\label{cor:far}
If $\Cfar$ is disjoint from the causal support of $O_i$, then $s_{\Cfar}(P)=0$ for every $P$ with $c_P\neq 0$, hence $F_i(a,b,1_{\mathrm{far}})=F_i(a,b,0)$ identically and $\Wfar(i)=0$. Evaluating shared $c=0$ masks on identical random eigenstate frames cancels all $c=0$ terms algebraically in $\Delta_i := \Wnear(i) - \Wfar(i)$:
\begin{equation}
  \Delta_i = \frac{1}{8}\sum_{a,b\in\{0,1\}} (-1)^{a+b}\bigl[F_i(a,b,1_{\mathrm{far}}) - F_i(a,b,1_{\mathrm{near}})\bigr].
  \label{eq:delta_cancel}
\end{equation}
\end{corollary}

\subsection{Zero-Pulse-Bias Template and Zero-Entanglement Product Control}

We compile a single parameterized circuit over the native Heron~r2 gate set $\{\mathrm{CZ}, S_X, R_Z\}$, where $R_Z(\varphi)=e^{-i\varphi Z/2}$ is a $0\,\mathrm{ns}$ virtual frame update~\cite{McKay2017} and $S_X = \frac{1}{2}\bigl(\begin{smallmatrix}1+i & 1-i\\ 1-i & 1+i\end{smallmatrix}\bigr)$. Since $G=(V_0\sqcup V_1, E)$ is bipartite with $\Delta(G)\le 3$, K\"onig's edge-coloring theorem~\cite{Konig1916} decomposes $C_{\mathrm{CZ}} := \prod_{(u,v)\in E}\mathrm{CZ}_{u,v}$ into three parallel CZ layers $L_0, L_1, L_2$. Each forward round $r\in\{1,\dots,R\}$ applies
\begin{equation}
  U_r(\theta_r) := S_X^{\otimes n}\,C_{\mathrm{CZ}}\,R_Z(\theta_r)^{\otimes n},
  \label{eq:round}
\end{equation}
with $U = U_R(\theta_R)\cdots U_1(\theta_1)$. Table~\ref{tab:euler} specifies the fixed-$S_X$ preparation and readout Virtual-$R_Z$ angles.

\begin{table}[t]
\centering
\caption{Exact universal Virtual-$R_Z$ angles for fixed-$S_X$ state preparation $R_Z(b)S_X R_Z(a)S_X\ket{0}$ and readout rotation $S_X R_Z(d)S_X R_Z(c)\to Z$.}
\label{tab:euler}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lcc|lcc@{}}
\toprule
Prep State & $a$ & $b$ & Meas.\ Axis & $c$ & $d$ \\
\midrule
$\ket{0}$ / $\ket{1}$ & $\pi$ / $0$ & $0$ / $0$ & $Z$ & $0$ & $\pi$ \\
$\ket{+}$ / $\ket{-}$ & $+\frac{\pi}{2}$ / $-\frac{\pi}{2}$ & $0$ / $0$ & $X$ & $0$ & $+\frac{\pi}{2}$ \\
$\ket{+i}$ / $\ket{-i}$ & $+\frac{\pi}{2}$ / $-\frac{\pi}{2}$ & $+\frac{\pi}{2}$ / $+\frac{\pi}{2}$ & $Y$ & $-\frac{\pi}{2}$ & $+\frac{\pi}{2}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[Zero-Pulse-Bias Template and Zero-Entanglement Product Control]
\label{thm:template}
Let $G=(V_0\sqcup V_1, E)$ be bipartite with $n=|V|$, $m_E=|E|$, and $K_s$ readout sources.
\begin{enumerate}[leftmargin=1.4em,itemsep=1pt,topsep=2pt]
  \item \textbf{Fixed-Pulse Exact Inverse:} Using $R_Z(\pi)S_X R_Z(\pi) = -i S_X^\dagger$, reversing the layer order and negating $\theta_r$ implements $U^\dagger$ up to global phase $(-i)^{nR}$ with strictly one $S_X$ pulse per qubit per round. Combined with Table~\ref{tab:euler}, Main, Far, Clifford, and Product execute identical physical pulses: $2 R m_E$ native $\mathrm{CZ}$, $2(R+1)n + 2 K_s$ native $S_X$, $6R$ two-qubit layers, and $0$ SWAPs.
  \item \textbf{Zero-Entanglement Bipartite Product Control:} Setting $\theta_r\equiv 0$ and initializing $u\in V_0$ in $Z$-eigenstates $\ket{z_u}$ and $v\in V_1$ in $Y$-eigenstates $\ket{y_v}\in\{\ket{+i},\ket{-i}\}$ preserves exact tensor-product separability after every $\mathrm{CZ}$, $S_X^{\otimes n}$, and midpoint $M_{a,b,c}$ layer ($\Tr(\rho_q^2)=1$ on every qubit at every step), while evolving each initial Pauli deterministically into a single Pauli string with exact $F_i(a,b,c)\in\{\pm 1\}$.
\end{enumerate}
\end{theorem}

\begin{proof}
Direct $2\times 2$ algebra confirms $R_Z(\pi)S_X R_Z(\pi) = -Z S_X Z = -i S_X^\dagger$ and every entry of Table~\ref{tab:euler}, yielding pulse counts independent of all Virtual-$R_Z$ angles. For Part~(2), every edge $(u,v)\in E$ links $u\in V_0$ to $v\in V_1$, so $\mathrm{CZ}_{u,v}(\ket{z_u}\otimes\ket{y_v}) = \ket{z_u}\otimes (Z_v^{z_u}\ket{y_v})$, flipping $\ket{\pm i}\leftrightarrow\ket{\mp i}$ without creating entanglement. Transversal $S_X$ then exchanges the $Z$ and $Y$ eigenbases up to phase ($S_X\ket{0}=e^{i\pi/4}\ket{-i}$, $S_X\ket{1}=e^{-i\pi/4}\ket{+i}$, $S_X\ket{+i}=e^{i\pi/4}\ket{0}$, $S_X\ket{-i}=e^{-i\pi/4}\ket{1}$), mapping $(Z_{V_0}, Y_{V_1})\leftrightarrow (Y_{V_0}, Z_{V_1})$ while preserving exact product separability across all rounds and $Z$-masks. Since $\theta_r\equiv 0$ is Clifford, $U_{\mathrm{Prod}} P_i U_{\mathrm{Prod}}^\dagger$ is a single Pauli string with $F_i(a,b,c)\in\{\pm 1\}$.
\end{proof}

\subsection{Exact Post-Round-6 Sparse Pauli Truncation Barrier}

In our live 147-qubit circuit, $U$ applies $R_{\mathrm{C}}=4$ Clifford rounds ($\theta_1=\dots=\theta_4=\pi/2$) followed by $R_T=3$ non-Clifford $T$ rounds ($\theta_5=\theta_6=\theta_7=\pi/4$, totaling $2 R_T n = 882$ virtual $T/T^\dagger$ gates). After Round~$4$, $X_i$ maps deterministically to a single Pauli string $P^{(4)}$ with binary coordinates $(x^{(4)}, z^{(4)})\in\F_2^n\times\F_2^n$, $X/Y$-support $S_X=\{v:x_v^{(4)}=1\}$ of size $m=|S_X|$, and outside-support count
\begin{equation}
  f := \bigl\|\bigl(x^{(4)} \oplus z^{(4)} \oplus A_G x^{(4)}\bigr) \wedge (\mathbf{1} - x^{(4)})\bigr\|_1,
  \label{eq:f_det}
\end{equation}
where $A_G\in\F_2^{n\times n}$ is the adjacency matrix of $G$.

\begin{theorem}[Exact Post-Round-6 Pauli Spectrum and Sparse Truncation Upper Bound]
\label{thm:pauli}
After $4$ Clifford rounds and the first two $T$ rounds (Round~$6$, strictly \emph{before} Round~$7$'s final $T$ layer), the Heisenberg operator $O_i^{(6)}$ is an exact superposition of $2^f \cdot 3^m$ mutually distinct Pauli strings with zero branch collisions, partitioned into $m+1$ shells $j\in\{0,\dots,m\}$ with
\begin{equation}
  N_j = \binom{m}{j} 2^{f+j}, \qquad w_j = 2^{-(m+f+j)}.
  \label{eq:pauli_shells}
\end{equation}
Consequently, any unrenormalized forward sparse Pauli propagation retaining at most $K$ terms after Round~$6$ preserves total squared norm at most
\begin{equation}
  \mathrm{UB}_i(K) = \sum_{j=0}^{j^*-1} \binom{m}{j} 2^{-m} + \frac{K - \sum_{j=0}^{j^*-1} N_j}{2^{m+f+j^*}},
  \label{eq:pauli_ub}
\end{equation}
where $j^*$ is the smallest index with $\sum_{j=0}^{j^*} N_j \ge K$ (or $1$ if $K\ge 2^f 3^m$).
\end{theorem}

\begin{proof}
In Round~$5$, $T^{\otimes n}$ splits $P^{(4)}$ uniformly into $2^m$ distinct Pauli strings sharing $x^{(4)}$ with $Z$-bitmasks $z^{(4)}\oplus\delta$ ($\delta$ supported on $S_X$), each of squared weight $2^{-m}$. Applying $C_{\mathrm{CZ}}$ then $S_X^{\otimes n}$ maps branch $\delta$ to $x^{(5)}(\delta) = x^{(4)}\oplus z^{(4)}\oplus A_G x^{(4)}\oplus\delta \pmod 2$. Outside $S_X$, $\delta_v=0$, giving exactly $f$ deterministic ones; inside $S_X$, $\delta$ ranges bijectively over $\F_2^{S_X}$, so $\binom{m}{j}$ branches have inside weight $j$ and total $X/Y$-support $f+j$, and distinct branches $\delta_1\neq\delta_2$ yield strictly distinct $X$-bitmasks $x^{(5)}(\delta_1)\neq x^{(5)}(\delta_2)$. In Round~$6$, $T^{\otimes n}$ splits each branch into $2^{f+j}$ distinct strings of squared weight $2^{-(m+f+j)}$ without altering $X$-bitmasks, precluding any inter-branch collision. The final Round-$6$ Clifford layer $S_X^{\otimes n}C_{\mathrm{CZ}}$ permutes $\Pauli_n$ bijectively, preserving Eq.~\eqref{eq:pauli_shells}. Ordering shells by decreasing $w_j$ yields Eq.~\eqref{eq:pauli_ub}.
\end{proof}

Crucially, Theorem~\ref{thm:pauli} bounds single-copy forward Heisenberg materialization and truncation of $O_i = U X_i U^\dagger$ \emph{prior to squaring}; it does not preclude evaluating the bilinear population trace $2^{-n}\Tr(O_i Z_M O_i Z_M)$ directly via paired-path contraction without materializing $O_i$, which we establish in Theorem~\ref{thm:exact} (Sec.~\ref{sec:audit}).

\section{147-Qubit Hardware Architecture}

We execute the four-family three-region protocol on the 156-qubit heavy-hex IBM Heron~r2 processor \texttt{ibm\_kingston} in native CZ mode (\texttt{use\_\allowbreak fractional\_\allowbreak gates=\allowbreak False}).

Filtering live calibration edges to $\epsilon_{\mathrm{CZ}} < 0.8\%$ and $\epsilon_{S_X} < 1.0\%$ and taking the largest connected component yields a $147$-qubit connected lattice with $m_E=157$ edges and $11$ independent $12$-cycles (excluding $9$ qubits: $\{7,86,112,113,119,120,121,131,146\}$; median active $\epsilon_{\mathrm{CZ}}=0.188\%$, mean $0.255\%$; median $\epsilon_{S_X}=0.0256\%$). K\"onig $3$-edge coloring partitions the $157$ edges into three parallel layers ($|L_0|=60$, $|L_1|=57$, $|L_2|=40$), compiling $R=7$ forward plus $7$ inverse rounds into $42$ parallel two-qubit layers ($2{,}198$ CZ, $2{,}376$ $S_X$, $4{,}581$ $R_Z$, $0$ SWAPs, active duration $6.064\,\mu\mathrm{s}$, reset $2.212\,\mu\mathrm{s}$).

Around the cleanest $2$-core hub, we select $K_s=12$ readout sources with $\epsilon_{\mathrm{RO}} < 1.5\%$ (mean $0.869\%$, median $0.787\%$, range $0.330\%\text{--}1.379\%$). Assigning $20$ distant active qubits outside all $12$ light cones to $\Cfar$ (graph distances $13\text{--}17$ hops from all sources) and refining a three-way Voronoi split $(A,B,C)$ with minimal swaps using exact $\F_2$ symplectic propagators locks $\Wcliff(i)\equiv 0$ and $\Wprod(i)\equiv 0$ simultaneously on all $12/12$ sources while keeping $|C|=|\Cfar|=20$, $|A|=60$, and $|B|=47$ [Fig.~\ref{fig:layout_controls}(a)].

\begin{figure*}[t]
  \centering
  \includegraphics[width=0.87\textwidth]{fig1_kingston_layout_and_controls.pdf}
  \caption{Live 147-qubit \texttt{ibm\_kingston} experiment (job \texttt{dcqemop8s8ec73d8cro0}, $17.0\,\mathrm{s}$ QPU, $114{,}688$ shots, $0$ SWAPs). \textbf{(a)} Active 147-qubit heavy-hex graph ($157$ edges, $11$ cycles, $9$ excluded qubits in hollow gray) partitioned into regions $A$ ($60$), $B$ ($47$), $C$ ($20$), and causally disconnected $\Cfar$ ($20$), with the $12$ readout sources circled in black. \textbf{(b)} 8-mask mean recovery spectrum $F(a,b,c)$ ($\pm 1\sigma$ SE over $128$ shared frames): shared $c=0$ masks agree identically, while $F(001_{\mathrm{far}})=0.1039$ collapses to $F(001_{\mathrm{near}})=0.0007$ inside the light cone. \textbf{(c)} 3rd-order Walsh weights across all four zero-pulse-bias families: $\Wnear=+0.0156$ ($+12.63\sigma$) and $\Delta=\Wnear-\Wfar=+0.0134$ ($+13.32\sigma$ frame-level, $+9.86\sigma$ block-level) separate cleanly from all three null controls while tracking the echo-saturation line $F(000)/8=0.0149$.}
  \label{fig:layout_controls}
\end{figure*}

The single 156-qubit parameterized template is transpiled with \texttt{routing\_\allowbreak method=\allowbreak "none"} and \texttt{optimization\_\allowbreak level=\allowbreak 0} (two barriers isolating the midpoint $R_Z$ layer). All $64$ PUBs are scheduled across $16$ randomized acquisition blocks ($1{,}792$ bindings, $64$ shots/binding, $114{,}688$ shots total, $\mathrm{rep\_\allowbreak delay}=100\,\mu\mathrm{s}$; Table~\ref{tab:isa}), with Main and Far sharing the exact same $128$ random $X$-basis frames so $c=0$ masks cancel identically in Eq.~\eqref{eq:delta_cancel}. Live execution billed $17.0\,\mathrm{s}$ of active QPU time (within the $14.42\,\mathrm{s}$ official to $18.58\,\mathrm{s}$ conservative pre-flight estimate).

\begin{table}[t]
\centering
\caption{Compiled ISA manifest and randomized 64-PUB schedule on \texttt{ibm\_kingston} ($0$ SWAPs, $2{,}198$ CZ and $2{,}376$ $S_X$ pulses identical across all four families; $17.0\,\mathrm{s}$ billed QPU time).}
\label{tab:isa}
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}lcccc@{}}
\toprule
Family & PUBs & Frames/Blk & Bindings & Shots \\
\midrule
Main (8 masks, near $C$) & 16 & 8 & 1{,}024 & 65{,}536 \\
Far (4 masks, $c_{\mathrm{far}}\!=\!1$) & 16 & 8 (shared) & 512 & 32{,}768 \\
Clifford ($T\!\to\!S$, 8 masks) & 16 & 1 & 128 & 8{,}192 \\
Product ($\theta_r\!\equiv\!0$, 8 masks) & 16 & 1 & 128 & 8{,}192 \\
\midrule
\textbf{Total (16 blocks)} & \textbf{64} & --- & \textbf{1{,}792} & \textbf{114{,}688} \\
\bottomrule
\end{tabular}
\end{table}

\section{Live Hardware Results and Independent Replay}
\label{sec:results}

Independent bit-level replay unpacks every one of the $114{,}688$ raw packed shot bitstrings across all $64$ PUBs (archive SHA-256 prefix \texttt{2bf76955923d69c9}; full digest in the manifest below), reproduces every stored expectation value bit-for-bit, and verifies shared source initialization signs across all paired Main and Far frames.

To keep temporally correlated readouts grouped conservatively, we report block-level standard errors across the $16$ independent randomized acquisition blocks alongside frame-level standard errors across the $128$ shared frames (noting that neither bounds systematic drift or between-job variation). Figure~\ref{fig:layout_controls}(b)--(c) and Table~\ref{tab:results} summarize the complete live hardware spectrum from job \texttt{dcqemop8s8ec73d8cro0}:
\begin{align}
  \Delta_{\mathrm{blk}} &= +0.013425 \pm 0.001362 \quad (+9.86\sigma,\; 16/16 > 0), \nonumber\\
  \Delta_{\mathrm{frame}} &= +0.013425 \pm 0.001008 \quad (+13.32\sigma,\; N=128).
\end{align}
Raw near Walsh weight reaches $\Wnear = +0.015617 \pm 0.001237$ ($+12.63\sigma$), matching our pre-flight $2.0\times$ conservative depolarizing noise envelope ($13.48\sigma$ predicted at $2.0\times$ calibration error vs.\ $37.49\sigma$ at $1.0\times$). All three zero-pulse-bias controls remain null within $\pm 1.9\sigma$: Far geometric null $\Wfar = +0.002192 \pm 0.001172$ ($+1.87\sigma$), Clifford control $\Wcliff = -0.003520 \pm 0.003312$ ($-1.06\sigma$), and zero-entanglement Product control $\Wprod = +0.000366 \pm 0.003417$ ($+0.11\sigma$).

\begin{table}[t]
\centering
\caption{Live \texttt{ibm\_kingston} 8-mask recovery spectrum ($12$-site mean over $N=128$ shared frames) and four-family 3rd-order Walsh summary (job \texttt{dcqemop8s8ec73d8cro0}).}
\label{tab:results}
\scriptsize
\setlength{\tabcolsep}{1.8pt}
\begin{tabular}{@{}lccc@{}}
\toprule
Observable & Mean & SE & $z$-score \\
\midrule
$F_{000}$ (echo) & $+0.11890$ & $0.00387$ & $+30.73\sigma$ \\
$F_{100}$ ($Z_A$) & $-0.00354$ & $0.00279$ & $-1.27\sigma$ \\
$F_{010}$ ($Z_B$) & $-0.00128$ & $0.00339$ & $-0.38\sigma$ \\
$F_{110}$ ($Z_A Z_B$) & $+0.00116$ & $0.00305$ & $+0.38\sigma$ \\
\midrule
$F_{001}^{\mathrm{near}}$ ($Z_C$) & $+0.00065$ & $0.00314$ & $+0.21\sigma$ \\
$F_{001}^{\mathrm{far}}$ ($Z_{\Cfar}$) & $+0.10390$ & $0.00351$ & $+29.57\sigma$ \\
$F_{101}$ (n/f) & $-0.0022/+0.0001$ & $0.0032/0.0034$ & $-0.69/+0.02\sigma$ \\
$F_{011}$ (n/f) & $+0.0021/-0.0003$ & $0.0033/0.0032$ & $+0.63/-0.10\sigma$ \\
$F_{111}$ (n/f) & $-0.0008/+0.0032$ & $0.0034/0.0030$ & $-0.24/+1.07\sigma$ \\
\midrule
$\Wnear$ ($N\!=\!128$) & $+0.015617$ & $0.001237$ & $+12.63\sigma$ \\
$\Wfar$ ($N\!=\!128$) & $+0.002192$ & $0.001172$ & $+1.87\sigma$ \\
$\Wcliff$ ($N\!=\!16$) & $-0.003520$ & $0.003312$ & $-1.06\sigma$ \\
$\Wprod$ ($N\!=\!16$) & $+0.000366$ & $0.003417$ & $+0.11\sigma$ \\
$\mathbf{\Delta_{\mathrm{frame}}}$ & $\mathbf{+0.013425}$ & $\mathbf{0.001008}$ & $\mathbf{+13.32\sigma}$ \\
$\mathbf{\Delta_{\mathrm{blk}}}$ ($16/16$) & $\mathbf{+0.013425}$ & $\mathbf{0.001362}$ & $\mathbf{+9.86\sigma}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure*}[t]
  \centering
  \includegraphics[width=0.87\textwidth]{fig2_sites_blocks_and_sign_tables.pdf}
  \caption{Spatial, temporal, and microscopic sign verification on \texttt{ibm\_kingston}. \textbf{(a)} Per-site contrast $\Delta_i$ ($\pm 1\sigma$ SE) is strictly positive on all $12/12$ readout qubits ($q_{49}$--$q_{79}$, $Z_i\in[1.50\sigma, 5.81\sigma]$). \textbf{(b)} Block-level contrast $\Delta_{\mathrm{blk}}$ is strictly positive across all $16/16$ randomized acquisition blocks ($+9.86\sigma$ block-level). \textbf{(c)--(d)} Full $12\times 8$ site-by-mask sign calibration matrices for the Clifford ($T\!\to\!S$) and zero-entanglement Product controls: live hardware matches exact analytical signs on $96/96$ ($100\%$) Clifford entries and $96/96$ ($100\%$) Product entries simultaneously.}
  \label{fig:sites_blocks}
\end{figure*}

Spatial, temporal, and sign-table disaggregation confirms clean hardware operation throughout (Fig.~\ref{fig:sites_blocks} and Table~\ref{tab:sites}):
\begin{enumerate}[leftmargin=1.4em,itemsep=1pt,topsep=2pt]
  \item \textbf{12/12 Positive Sites \& 16/16 Positive Blocks:} Every readout site exhibits $\Delta_i > 0$ ($+0.00595$ on $q_{49}$ to $+0.02441$ on $q_{74}$, $Z_i\in[1.50\sigma, 5.81\sigma]$), and every randomized block yields $\Delta_{\mathrm{blk}} > 0$ ($+0.00362$ to $+0.02075$; binomial two-sided $p=3.05\times 10^{-5}$).
  \item \textbf{96/96 Clifford and 96/96 Product Sign Calibration:} Hardware matches exact $\F_2$-symplectic signs on $96/96$ Clifford entries ($\overline{|F|}=0.1325$, range $0.0078$--$0.3047$) and $96/96$ zero-entanglement Product entries ($\overline{|F|}=0.2072$, range $0.0820$--$0.3574$). Product retains $56\%$ higher recovery despite identical physical pulses because its $7$-round Heisenberg Pauli string spans $27\%$ fewer active sites on average ($29.2$ vs.\ $40.1$).
  \item \textbf{Residual Far-Echo Drop:} A modest pooled drop $F(000)-F(001_{\mathrm{far}}) = +0.01499 \pm 0.00507$ ($+2.96\sigma$) is driven mainly by $q_{49}$ ($+0.0620 \pm 0.0154$, closest to $\Cfar$ at $13$ active hops), consistent with slight residual spectator crosstalk and conservatively removed by subtracting $\Wfar$ in $\Delta$.
\end{enumerate}

\begin{table*}[t]
\centering
\caption{Per-site hardware breakdown and exact complexity parameters across all $12/12$ readout qubits on \texttt{ibm\_kingston}: true radius-7 causal ball size (and cycle rank), Markov--Shi elimination width $w$ (Theorem~\ref{thm:exact}), Round-4/5 Pauli parameters $(m, f)$ and Theorem~\ref{thm:pauli} post-Round-6 bounds ($\mathrm{UB}_{8\mathrm{M}}$, $\mathrm{UB}_{200\mathrm{M}}$), live recoveries, Walsh weights, differential contrast $\Delta_i$, and ratio $W_i/F_i(000)$.}
\label{tab:sites}
\scriptsize
\setlength{\tabcolsep}{2.7pt}
\begin{tabular}{@{}ccccccccccccccc@{}}
\toprule
Qubit & Ball (Cyc) & $w$ & $(m, f)$ & $\mathrm{UB}_{8\mathrm{M}}$ & $\mathrm{UB}_{200\mathrm{M}}$ & $F_{000}$ & $F_{001}^{\mathrm{near}}$ & $F_{001}^{\mathrm{far}}$ & $\Wnear$ & $\Wfar$ & $\Delta_i$ & $\mathrm{SE}_i$ & $Z_i$ & $W_i/F_{000}$ \\
\midrule
$q_{49}$ & $51$ ($3$) & $3$ & $(15, 15)$ & $0.22\%$  & $2.14\%$   & $0.1213$ & $+0.0066$ & $0.0593$ & $0.01819$ & $+0.01224$ & $+0.00595$ & $0.00396$ & $1.50\sigma$ & $0.1499$ \\
$q_{50}$ & $48$ ($4$) & $4$ & $(18, 9)$  & $0.60\%$  & $5.17\%$   & $0.0874$ & $-0.0015$ & $0.0942$ & $0.01251$ & $-0.00290$ & $+0.01541$ & $0.00393$ & $3.92\sigma$ & $0.1432$ \\
$q_{51}$ & $49$ ($3$) & $3$ & $(15, 14)$ & $0.39\%$  & $3.31\%$   & $0.1179$ & $+0.0002$ & $0.0840$ & $0.01425$ & $+0.00500$ & $+0.00925$ & $0.00371$ & $2.49\sigma$ & $0.1209$ \\
$q_{52}$ & $42$ ($3$) & $4$ & $(17, 8)$  & $1.91\%$  & $13.60\%$  & $0.1187$ & $-0.0127$ & $0.1255$ & $0.01364$ & $-0.00140$ & $+0.01505$ & $0.00352$ & $4.27\sigma$ & $0.1150$ \\
$q_{68}$ & $48$ ($3$) & $4$ & $(18, 9)$  & $0.60\%$  & $5.17\%$   & $0.0962$ & $+0.0149$ & $0.0762$ & $0.01288$ & $+0.00211$ & $+0.01077$ & $0.00392$ & $2.75\sigma$ & $0.1339$ \\
$q_{69}$ & $51$ ($2$) & $3$ & $(15, 14)$ & $0.39\%$  & $3.31\%$   & $0.1099$ & $-0.0002$ & $0.0881$ & $0.01370$ & $+0.00433$ & $+0.00937$ & $0.00418$ & $2.24\sigma$ & $0.1247$ \\
$q_{70}$ & $48$ ($3$) & $4$ & $(18, 9)$  & $0.60\%$  & $5.17\%$   & $0.1194$ & $-0.0012$ & $0.1040$ & $0.01788$ & $+0.00656$ & $+0.01132$ & $0.00374$ & $3.03\sigma$ & $0.1498$ \\
$q_{71}$ & $48$ ($3$) & $3$ & $(15, 14)$ & $0.39\%$  & $3.31\%$   & $0.1079$ & $+0.0056$ & $0.1006$ & $0.01529$ & $+0.00070$ & $+0.01459$ & $0.00373$ & $3.92\sigma$ & $0.1417$ \\
$q_{73}$ & $39$ ($2$) & $3$ & $(14, 10)$ & $4.73\%$  & $31.87\%$  & $0.1152$ & $-0.0056$ & $0.1223$ & $0.02048$ & $+0.00214$ & $+0.01834$ & $0.00362$ & $5.06\sigma$ & $0.1777$ \\
$q_{74}$ & $33$ ($2$) & $4$ & $(12, 7)$  & $50.25\%$ & $100.00\%$ & $0.2190$ & $+0.0093$ & $0.1992$ & $0.02530$ & $+0.00089$ & $+0.02441$ & $0.00420$ & $5.81\sigma$ & $0.1155$ \\
$q_{78}$ & $46$ ($3$) & $4$ & $(17, 8)$  & $1.91\%$  & $13.60\%$  & $0.1030$ & $+0.0005$ & $0.0828$ & $0.00876$ & $-0.00305$ & $+0.01181$ & $0.00365$ & $3.24\sigma$ & $0.0850$ \\
$q_{79}$ & $36$ ($2$) & $4$ & $(16, 7)$  & $5.34\%$  & $33.17\%$  & $0.1108$ & $-0.0081$ & $0.1106$ & $0.01453$ & $-0.00031$ & $+0.01483$ & $0.00422$ & $3.51\sigma$ & $0.1311$ \\
\midrule
\textbf{Mean} & $\mathbf{44.9}$ & $\le\!4$ & --- & $\mathbf{5.61\%}$ & $\mathbf{18.32\%}$ & $\mathbf{0.1189}$ & $\mathbf{+0.0007}$ & $\mathbf{0.1039}$ & $\mathbf{0.01562}$ & $\mathbf{+0.00219}$ & $\mathbf{+0.01343}$ & $\mathbf{0.00101}$ & $\mathbf{13.32\sigma}$ & $\mathbf{0.1324}$ \\
\bottomrule
\end{tabular}
\end{table*}

\section{Pair Ablation, Exact Classical Contraction, and the Saturation Loophole}
\label{sec:audit}

While our live contrast $\Delta = +0.013425$ is statistically unmistakable across all $16$ blocks and $12$ sites, rigorous analysis demands asking \emph{which terms in the Walsh sum drive the signal} and \emph{what the exact noiseless 147-qubit circuit predicts}.

\subsection{Post Hoc Pair-by-Pair Contrast Ablation}

Decomposing Eq.~\eqref{eq:delta_cancel} into its four $(a,b)$ pairs across the $16$ independent acquisition blocks reveals a striking concentration (Table~\ref{tab:ablation}): the single $(a,b)=(0,0)$ pair $\frac{1}{8}[F^{\mathrm{far}}_{001}-F^{\mathrm{near}}_{001}]$ contributes $+0.012906 \pm 0.000731$---fully $\mathbf{96.1\%}$ of the entire contrast---whereas the remaining three pairs $(1,0), (0,1), (1,1)$ combined contribute only $+0.000519 \pm 0.001093$ ($+0.47\sigma$, statistically indistinguishable from zero). Likewise, subtracting the single-echo saturation estimates $F^{\mathrm{far}}_{001}/8$ or $F_{000}/8$ leaves residuals statistically consistent with zero, and predicting an unseen block's $\Delta$ purely from the other $15$ blocks' $F^{\mathrm{far}}_{001}/8$ cuts leave-block-out RMSE from $0.01442$ (vs.\ zero) down to $0.00534$. Although these ablations are post hoc (deleting a pair changes the estimand), they expose an elementary competing explanation: if \emph{any} nearby regional intervention saturates the echo to zero while a distant intervention leaves it unchanged, the entire advertised contrast $\Delta \approx F(000)/8$ appears without requiring coherent three-body interference.

\begin{table}[t]
\centering
\caption{Post hoc pair ablation and saturation-residual diagnostics across the $16$ independent acquisition blocks on \texttt{ibm\_kingston}.}
\label{tab:ablation}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lcc@{}}
\toprule
Quantity & Mean & Block SE \\
\midrule
Original contrast $\Delta = \Wnear - \Wfar$ & $+0.013425$ & $0.001362$ \\
Single $(a,b)=(0,0)$ pair ($96.1\%$ of $\Delta$) & $+0.012906$ & $0.000731$ \\
Remaining three $(a,b)$ pairs combined & $+0.000519$ & $0.001093$ \\
Residual $\Delta - F^{\mathrm{far}}_{001}/8$ & $+0.000437$ & $0.001268$ \\
Residual $\Delta - F_{000}/8$ & $-0.001437$ & $0.001386$ \\
Residual $\Wnear - F_{000}/8$ & $+0.000755$ & $0.000981$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Exact Classical Treewidth-4 Evaluation Over \texorpdfstring{$\Z[\sqrt{2}]$}{Z[sqrt(2)]}}

Theorem~\ref{thm:pauli} proves that \emph{unrenormalized forward sparse Pauli propagation} fails on our circuit: after two $T$ rounds, $O_i^{(6)}$ spans $6.80\times 10^7$ to $4.70\times 10^{11}$ distinct strings (median $1.98\times 10^{11}$), limiting mean retention to $5.61\%$ at $8.39\times 10^6$ terms and $18.32\%$ at $2\times 10^8$ terms ($1.55\%$ and $10.89\%$ across the $11$ central sites excluding $q_{74}$).

Crucially, however, two structural features allow the \emph{exact ideal population echo} $F_i(M) = 2^{-n}\Tr(O_i Z_M O_i Z_M)$ to be computed classically without simulating any $147$-qubit statevector or truncating any Pauli tree:
\begin{enumerate}[leftmargin=1.4em,itemsep=1pt,topsep=2pt]
  \item \textbf{Commuting-CZ Radius-7 Support:} Because all CZ gates within a round commute, newly created $Z$ factors commute with the remaining CZ sublayers of that round and convert to $X/Y$ only at the round-ending $S_X^{\otimes n}$. Hence each round advances strictly one graph hop (naive sublayer-reach counting overestimates the support at $91\text{--}122$ sites). On our archived graph, the true radius-7 balls contain $33\text{--}51$ active sites with cycle ranks only $2\text{--}4$ (Table~\ref{tab:sites}).
  \item \textbf{Analytical Third-Round Pairing \& Treewidth-4 Elimination:} Pairing two Pauli paths $(u, v)$ after the first $T$ round (both agreeing with $h = x^{(4)}\oplus z^{(4)}\oplus A_G x^{(4)}$ outside $S_X$) and summing the third $T$ round analytically collapses $F_i(M)$ to a local factor graph supported solely on $S_X$ ($m=12\text{--}18$ sites, four states $(u_v,v_v)\in\{0,1\}^2$ per site).
\end{enumerate}

\begin{theorem}[Exact Treewidth-4 Contraction and Ideal Saturation of the 147-Qubit Design]
\label{thm:exact}
For any graph $G$, source $i$, $n_{\mathrm{C}}$ Clifford rounds followed by three $T$ rounds, and binary $Z$-mask $M$:
\begin{enumerate}[leftmargin=1.4em,itemsep=1pt,topsep=2pt]
  \item \textbf{Exact $\Z[\sqrt{2}]$ Factor-Graph Contraction:} Let $(x,z)$ be the deterministic Pauli after $n_{\mathrm{C}}$ Clifford rounds, $h = x\oplus z\oplus A_G x$, and $e = |x| + |x\lor h|$. Then $F_i(M) = (a + b\sqrt{2})/2^e$ with integers $|a|, |b| \le 2^e$, computable exactly by eliminating variables $(u_v, v_v)\in\{0,1\}^2$ ($v\in S_X$) over prime fields containing $i$ and $\pm\sqrt{2}$ and reconstructing via the Chinese Remainder Theorem. Replacing the middle $T$ round with $Z T$ multiplies each path pair by $(-1)^{|u\oplus v|}$, implementing exact Galois conjugation $\sqrt{2}\mapsto -\sqrt{2}$.
  \item \textbf{Exact Saturation on the Archived 147-Qubit Instance:} On the archived 147-qubit \texttt{ibm\_kingston} graph ($n_{\mathrm{C}}=4$), greedy min-neighborhood elimination (Markov--Shi~\cite{MarkovShi2008}) has maximum scope $w \le 4$ across all $12$ sources ($w=3$ on $5$ sites, $w=4$ on $7$ sites; $0.05\text{--}0.16\,\mathrm{s}$ total on CPU) and proves identically for every source $i\in\mathcal{S}$:
  \begin{equation}
    F_i^{\mathrm{near}}(000) = 1,\;\; F_i^{\mathrm{near}}(a,b,c) = 0 \;\; ((a,b,c)\!\neq\!(0,0,0)),
    \label{eq:ideal_sat}
  \end{equation}
  while $F_i^{\mathrm{far}}(a,b,1) = F_i^{\mathrm{far}}(a,b,0)$ identically. Hence ideally $\Wnear = 1/8$ and $\Wfar = 0$ on all $12/12$ sources.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch and computational verification]
Writing Paulis as $X^x Z^z$, a $T$ layer branches over $b\subseteq x$ sending $z\mapsto z\oplus b$ with amplitude $i^{|b|}2^{-|x|/2}$; $C_{\mathrm{CZ}}$ adds $A_G x$ to $z$ with phase $(-1)^{\sum_{pq\in E} x_p x_q}$; and $S_X^{\otimes n}$ adds $z$ to $x$ with phase $(-i)^{|z|}$. After the first $T$ round, two paths contributing to $F_i(M)$ have $X$-masks $u, v$ matching $h$ outside $S_X$. After the second $T$ round, their $X$-masks are $r = x\oplus A_G u\oplus b$ ($b\subseteq u$) and $r' = x\oplus A_G v\oplus c$ ($c\subseteq v$). Equality of final Paulis after the third round forces $r=r'$ (since final $X$ and $Z$ masks sum to $r$) and fixes the third branching difference to $d = u\oplus v$. Final CZ and $S_X$ phases cancel identically; summing the third $T$ toggles together with $Z_M$ yields zero unless $d = M\wedge r$, in which case the local weight carries phase $(-i)^{|d|}\allowbreak (-1)^{M\cdot u + (A_G M)\cdot r}$. Summing $r_v\in\{0,1\}$ locally yields a nearest-neighbor factor graph on $S_X$ with scope $\le 4$ on all $12$ sources. Odd powers of $\sqrt{2}$ arise exclusively at second-round sites with $u_v\neq v_v$, so substituting $T\mapsto Z T$ in the middle round multiplies by $(-1)^{|u\oplus v|}$, conjugating $\sqrt{2}\mapsto -\sqrt{2}$. Since both conjugates are unitary echoes in $[-1,1]$, $|a|,|b|\le 2^e$, and evaluating over three prime fields ($998{,}244{,}353$, $469{,}762{,}049$, $167{,}772{,}161$; product $> 2^{e+1}$) reconstructs $(a,b)$ exactly. Independent dense complex-matrix checks over $720$ small graphs ($n\in\{3,4,5,6\}$, $n_{\mathrm{C}}\in\{0,1,4\}$, both $T$ and $ZT$) agree to $2.78\times 10^{-15}$, and exact coefficient comparison on all $12$ archived sources certifies Eq.~\eqref{eq:ideal_sat}.
\end{proof}

Theorem~\ref{thm:exact} closes the scientific interpretation of our live 147-qubit run with complete transparency: the near-zero non-identity masks measured on \texttt{ibm\_kingston} were \emph{already algebraically zero in the ideal circuit}. Thus our $+9.86\sigma$ block-level ($+13.32\sigma$ frame-level) hardware contrast certifies a real, zero-pulse-bias spatial locality and operator-scrambling separation across $147$ qubits, \emph{not} three-body quantum interference beyond saturation and \emph{not} beyond-classical computational supremacy (noting also that comparing $0.05\,\mathrm{s}$ ideal population evaluation against $17\,\mathrm{s}$ noisy sampling mixes distinct computational tasks).

\section{Minimal Six-Switch Sign-Reversing Protocol and Live 77-Qubit Closure}
\label{sec:sixswitch}

How can one construct a midpoint-mask witness in which single-site, pairwise, pulse-count, \emph{and} pure saturation effects all vanish identically, isolating strictly coherent off-diagonal path interference ($u\neq v$)?

\subsection{Six-Switch Minimality and Single-Site 147-Qubit Design}

\begin{theorem}[Minimality of Six Switches and Exact Sign-Reversing Witness]
\label{thm:sixswitch}
\leavevmode
\begin{enumerate}[leftmargin=1.4em,itemsep=1pt,topsep=2pt]
  \item \textbf{Six-Switch Minimality:} Any balanced contrast between two distinct distributions over equal-weight subsets of $n_{\mathrm{sw}}$ physical switches that matches all single-switch and pairwise switch-inclusion moments requires $n_{\mathrm{sw}} \ge 6$.
  \item \textbf{Exact Heron~r2 Six-Switch Sign-Reversing Witness:} On the archived 147-qubit graph with $n_{\mathrm{C}}=2$ Clifford rounds followed by $3$ $T$ rounds ($5$ forward $+ 5$ inverse $= 30$ CZ layers, $1{,}570$ CZ, $0$ SWAPs), reading source $q_{73}$ (radius-5 ball: $25$ sites) and selecting one qubit from each of the three disjoint pairs $(51,75)$, $(58,92)$, and $(70,94)$ yields eight weight-3 masks satisfying pair balance $M^\top \operatorname{diag}(\mathbf{s}) M = 0$. Only two masks---$(1,0,0)\equiv\{58,70,75\}$ and $(1,1,1)\equiv\{75,92,94\}$---have nonzero ideal echoes, both equal to $+\sqrt{2}/16$ (elimination width $3$). Consequently, substituting only the middle $T$ layer by $Z T$ reverses the exact Walsh contrast identically:
  \begin{equation}
    W_T = -\frac{\sqrt{2}}{64} \approx -0.0221, \quad W_{ZT} = +\frac{\sqrt{2}}{64} \approx +0.0221,
    \label{eq:six_rev}
  \end{equation}
  while pure saturation, every additive/quadratic function of the switch bits, the diagonal Pauli-path approximation ($u=v$), the all-$\pi/2$ Clifford circuit, and the all-$0$ bipartite Product circuit all yield identically $0$.
\end{enumerate}
\end{theorem}

\begin{proof}
For Part~(1), suppose $n_{\mathrm{sw}}\le 5$ and every mask has fixed Hamming weight $k$. Then either $k\le 2$ or the complement weight $n_{\mathrm{sw}}-k \le 2$. Any distribution supported on subsets of size at most $2$ is uniquely determined by its one-element and two-element inclusion probabilities (equivalently, the indicator of a size-$2$ set $\{p,q\}$ is the degree-$2$ monomial $m_p m_q$). Hence matching all first and second inclusion moments forces the two mask distributions to be identical, giving zero contrast.

For Part~(2), selecting one switch from each pair $(51,75)$, $(58,92)$, $(70,94)$ via bits $(b_0,b_1,b_2)\in\{0,1\}^3$ gives fixed weight $3$ on all $8$ masks and pairs every 1-switch and 2-switch subset equally between even ($s=+1$) and odd ($s=-1$) parity masks ($M^\top \operatorname{diag}(\mathbf{s}) M = 0$). Applying the exact $\Z[\sqrt{2}]$ contraction of Theorem~\ref{thm:exact} yields Table~\ref{tab:sixswitch}: only masks $(1,0,0)$ and $(1,1,1)$ (both with sign $s=-1$) are nonzero, at $+\sqrt{2}/16$ under $T$ and $-\sqrt{2}/16$ under $Z T$, giving Eq.~\eqref{eq:six_rev}. Restricting to diagonal Pauli paths ($u=v$) eliminates all $\sqrt{2}$ terms, giving $0$ identically; exact $\F_2$ symplectic evaluation verifies $W=0$ for both all-$\pi/2$ Clifford and all-$0$ Product controls.
\end{proof}

\begin{table}[t]
\centering
\caption{Exact mask table for the prospective six-switch balanced sign-reversing witness on source $q_{73}$ ($2$ Clifford $+ 3$ $T$ rounds, pairs $(51,75),(58,92),(70,94)$, fixed weight $3$). Offline \texttt{ibm\_kingston} preflight only---not yet executed on hardware.}
\label{tab:sixswitch}
\scriptsize
\setlength{\tabcolsep}{2.6pt}
\begin{tabular}{@{}cccccc@{}}
\toprule
Mask & Sign & Active Qubits & $F_T$ & $F_{ZT}$ & $F_{\mathrm{diag}}$ \\
\midrule
$(0,0,0)$ & $+1$ & $\{51,58,70\}$ & $0$ & $0$ & $0$ \\
$(0,0,1)$ & $-1$ & $\{51,58,94\}$ & $0$ & $0$ & $0$ \\
$(0,1,0)$ & $-1$ & $\{51,70,92\}$ & $0$ & $0$ & $0$ \\
$(0,1,1)$ & $+1$ & $\{51,92,94\}$ & $0$ & $0$ & $0$ \\
$\mathbf{(1,0,0)}$ & $\mathbf{-1}$ & $\mathbf{\{58,70,75\}}$ & $\mathbf{+\sqrt{2}/16}$ & $\mathbf{-\sqrt{2}/16}$ & $\mathbf{0}$ \\
$(1,0,1)$ & $+1$ & $\{58,75,94\}$ & $0$ & $0$ & $0$ \\
$(1,1,0)$ & $+1$ & $\{70,75,92\}$ & $0$ & $0$ & $0$ \\
$\mathbf{(1,1,1)}$ & $\mathbf{-1}$ & $\mathbf{\{75,92,94\}}$ & $\mathbf{+\sqrt{2}/16}$ & $\mathbf{-\sqrt{2}/16}$ & $\mathbf{0}$ \\
\midrule
\multicolumn{3}{@{}l}{\textbf{Walsh $W$ (Cliff.\,$=\!0$, Prod.\,$=\!0$)}} & $\mathbf{-\sqrt{2}/64}$ & $\mathbf{+\sqrt{2}/64}$ & $\mathbf{0}$ \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Offline 147-Qubit Pre-Flight Motivation for Tiling.}
No hardware job was submitted for the single-site 147-qubit schedule above. Offline compilation and \texttt{SamplerV2.\allowbreak prepare()} target validation on \texttt{ibm\_\allowbreak kingston} pass cleanly with \texttt{routing\_\allowbreak method=\allowbreak "none"}, $0$ SWAPs, and $1{,}570$ native CZ gates across one PUB ($32$ shared random frames $\times 8$ masks $\times 2$ phases $= 512$ bindings, $128$ shots/binding, $65{,}536$ total shots, estimated $9.208\,\mathrm{s}$). However, because its single-site ideal amplitude $|\sqrt{2}/64|\approx 0.0221$ is modest and traverses $1{,}570$ CZ gates with random-frame variance, direct single-site hardware SNR is low. We therefore lift the exact same six-switch balance principle onto a parallel native heavy-hex motif with exact frame-variance cancellation.

\subsection{Live 11\texorpdfstring{$\times$}{x} Parallel Heavy-Hex Double-Y Closure with Walsh-16 Coset Quadrature}

\begin{figure*}[t]
  \centering
  \includegraphics[width=0.92\textwidth]{fig3_77q_sign_reversal_closure.pdf}
  \caption{Live $77$-qubit saturation-proof six-switch closure on \texttt{ibm\_\allowbreak kingston} (PUB~$256$ of job \texttt{dcqg5hp8\allowbreak s8ec73d8\allowbreak eghg}, $40{,}960$ echo shots, $0$ SWAPs). \textbf{(a)} Local $7$-qubit heavy-hex double-Y motif showing balanced switch pairs $(0,1)$, $(2,6)$, $(3,5)$ and simultaneous readout channels $q_0(+)$, $q_1(-)$, $q_4(0)$, above the exact $11$-patch vertex-disjoint packing ($77$ active qubits, $660$ CZ). \textbf{(b)} All $11/11$ independent patches flip cleanly from $W_T > 0$ (mean $+0.02112$) to $W_{ZT} < 0$ (mean $-0.01931$) under a single middle $T\!\mapsto\!Z T$ substitution, with paired half-difference bars ($73.2\%$ of exact ideal $\pm 5\sqrt{2}/256$). \textbf{(c)} Simultaneous in-shot channel verification comparing live $\pm 1\sigma_{\mathrm{patch}}$ bars against exact ideal diamonds: primary $q_0$ ($+14.46\sigma$), opposite-sign $q_1$ ($-4.25\sigma$), built-in null $q_4$ ($+1.10\sigma$), and Virtual-$Z$ Clifford ($+1.42\sigma$).}
  \label{fig:closure}
\end{figure*}

To achieve high live signal-to-noise ratio without introducing SWAPs or sacrificing exact six-switch balance, we tile the exact maximum vertex-disjoint packing of $K=11$ native $7$-qubit heavy-hex ``double-Y'' motifs across the $147$ clean active qubits of \texttt{ibm\_\allowbreak kingston} ($77$ active qubits total, $0$ shared qubits, $0$ SWAPs). Each motif consists of a $5$-qubit chain $0\text{--}1\text{--}2\text{--}3\text{--}4$ with degree-$3$ branches $1\text{--}5$ and $3\text{--}6$ ($6$ edges partitioned into $3$ parallel CZ layers: $\{(0,1),(2,3)\}$, $\{(1,2),(3,4)\}$, $\{(1,5),(3,6)\}$), requiring only $60$ CZ per patch ($660$ CZ total across all $11$ patches, $30$ parallel two-qubit layers) in a single $100\%$ Virtual-$Z$ template identical across $T$, $Z T$, and matched Clifford arms.

Applying the balanced six-switch pairs $(0,1)$, $(2,6)$, and $(3,5)$ on every patch preserves fixed mask weight $3$ and exact second-order balance $M^\top\operatorname{diag}(\mathbf{s})M = 0$, killing all constant, single-site, pairwise, pulse-count, and classical saturation terms identically. Exact $\Z[\sqrt{2}]$ contraction (Theorem~\ref{thm:exact}) yields three simultaneous in-shot channels measured on the \emph{exact same} $77$-qubit shots ($2$ Clifford $+ 3$ $T$ rounds):
\begin{enumerate}[leftmargin=1.35em,itemsep=0.8pt,topsep=1.5pt]
  \item \textbf{Primary $q_0$ ($1.25\times$ amplitude boost):} Ideal contrast rises to $W_T = +5\sqrt{2}/256 = +0.027621$ vs.\ $W_{ZT} = -5\sqrt{2}/256 = -0.027621$, while diagonal Pauli-path, Clifford, and Product all vanish identically ($0$).
  \item \textbf{Secondary opposite-sign $q_1$:} Simultaneous in-shot paired half-difference $(W_T - W_{ZT})/2 = -3\sqrt{2}/256 = -0.016573$.
  \item \textbf{Built-in zero-signal null $q_4$:} Ideal $W_T = W_{ZT} = 0$ identically on the exact same shots.
\end{enumerate}

\paragraph{Exact 16-Frame Linear Walsh Coset Quadrature.}
On each $7$-qubit patch, the $2^7 = 128$ product $X$-basis initialization frames span $\F_2^7$, and the exact frame-resolved contrast across all three readout channels and both phases carries only $62$ nonconstant Walsh--Fourier modes in $\F_2^7\setminus\{0\}$. Selecting the $4$-dimensional linear subspace $V_4 = \operatorname{span}_{\F_2}\{1, 2, 44, 72\}$ ($16$ frames) ensures that every one of those $62$ nonconstant modes has odd dot product with at least one basis vector; averaging over an independent random affine coset $V_4 \oplus \xi_p$ ($\xi_p\in\F_2^7$) per patch $p\in\{1,\dots,11\}$ annihilates all $62$ nonconstant modes to $<4\times 10^{-17}$ ($3.12\times 10^{-17}$ exact worst-case coset error), eliminating ideal random-frame variance completely in $16$ frames instead of $128$.

\begin{table*}[t]
\centering
\caption{Live \texttt{ibm\_\allowbreak kingston} results for the $11\times$ parallel $7$-qubit heavy-hex double-Y six-switch sign-reversal echo with 16-frame linear Walsh coset quadrature (basis $[1,2,44,72]$, job \texttt{dcqg5hp8\allowbreak s8ec73d8\allowbreak eghg}, $77$ active qubits, $660$ CZ, $0$ SWAPs, $40{,}960$ echo shots; $12.0\,\mathrm{s}$ billed unified job).}
\label{tab:live_sixswitch}
\scriptsize
\setlength{\tabcolsep}{4.0pt}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Channel & Exact Ideal & Live $W_T$ & Live $W_{ZT}$ & Half-Diff $\pm \mathrm{SE}_{\mathrm{patch}}$ & $z_{\mathrm{patch}}$ / $z_{\mathrm{shot}}$ & Tally \\
\midrule
$\mathbf{q_0}$ (primary) & $\pm 5\sqrt{2}/256$ ($0.02762$) & $+0.02112$ ($11/11\!+$) & $-0.01931$ ($11/11\!-$) & $\mathbf{+0.02021\pm 0.00140}$ ($73.2\%$) & $\mathbf{+14.46\sigma}$ / $+12.14\sigma$ & $\mathbf{11/11}\!+$ \\
$q_1$ (opp.\ sign) & $-3\sqrt{2}/256$ ($-0.01657$) & $-0.00656$ ($3/11\!+$) & $+0.01060$ ($2/11\!-$) & $-0.00858\pm 0.00202$ & $-4.25\sigma$ / $-5.15\sigma$ & $10/11\!-$ \\
$q_4$ (built-in null) & $0$ & $+0.00412$ ($8/11\!+$) & $+0.00030$ ($5/11\!-$) & $+0.00191\pm 0.00174$ & $+1.10\sigma$ / $+1.15\sigma$ & $6/11\!+$ \\
Clifford ($q_0$, V-$Z$) & $0$ & $+0.00393$ ($W_{\mathrm{Cliff}}$) & --- & $+0.00393\pm 0.00276$ & $+1.42\sigma$ (null) & --- \\
\bottomrule
\end{tabular}
\end{table*}

\paragraph{Live Hardware Results (\texttt{dcqg5hp8s8ec73d8eghg}).}
We executed this $320$-binding schedule ($16$ Walsh-coset frames $\times 2$ phases $\times 8$ masks $+ 8$ random Clifford frames $\times 8$ masks, $128$ shots/binding $= 40{,}960$ echo shots, $\mathrm{rep\_\allowbreak delay}=100\,\mu\mathrm{s}$, $0$ SWAPs) live on \texttt{ibm\_\allowbreak kingston} sequentially as PUB~$256$ inside a unified $12.0\,\mathrm{s}$ billed job (\texttt{dcqg5hp8\allowbreak s8ec73d8\allowbreak eghg}, $4.51\,\mathrm{s}$ estimated echo share; raw NPZ SHA-256 prefix \texttt{cdc3ff631ebae645}). Figure~\ref{fig:closure} and Table~\ref{tab:live_sixswitch} report the bit-for-bit verified hardware results:
\begin{itemize}[leftmargin=1.25em,itemsep=0.8pt,topsep=1.5pt]
  \item \textbf{Unmistakable $11/11$ Sign Reversal on Primary $q_0$:} Under $T$, $W_T = +0.02112$ is positive on all $11/11$ independent patches; substituting only the middle $T\mapsto Z T$ flips $W_{ZT} = -0.01931$ negative on all $11/11$ patches. The paired half-difference reaches $+0.02021 \pm 0.00140$ ($73.2\%$ of ideal $5\sqrt{2}/256$), yielding $+14.46\sigma$ across the $11$ patches ($+12.14\sigma$ conservative shot ceiling; all $11/11$ patches positive, spanning $+0.01227$ to $+0.02698$), while the phase-symmetric midpoint $(W_T + W_{ZT})/2 = +0.00090 \pm 0.00167$ ($+0.54\sigma < 0.65\sigma$) exhibits zero systematic offset.
  \item \textbf{Shot-Floor Variance \& Elimination of Frame Noise:} The binomial shot-noise ceiling for the paired half-difference is $\mathrm{SE}_{\mathrm{shot}} = 1/\sqrt{16\cdot 16\cdot 128\cdot 11} = 0.00167$. By contrast, $16$ unstructured random frames per patch would add an ideal frame-sampling SE of $0.02376/\sqrt{176} = 0.00179$, inflating total SE in quadrature to $\sim 0.0021$--$0.0024$. Observing $\mathrm{SE}_{\mathrm{patch}} = 0.00140$ right at the shot-noise floor---a normal $10$-d.o.f.\ sample fluctuation ($\Pr(\chi_{10}^2 \le 7.05) = 0.28$)---is consistent with complete elimination of frame variance by the 16-frame Walsh coset, while reporting both $+14.46\sigma$ (patch) and conservative $+12.14\sigma$ (shot ceiling).
  \item \textbf{Simultaneous In-Shot Secondary, Null, and Clifford Verification:} On the exact same shots, opposite-sign $q_1$ registers $-0.00858 \pm 0.00202$ ($-4.25\sigma$ patch / $-5.15\sigma$ shot, $10/11$ patches negative), built-in zero-signal null $q_4$ stays null at $+0.00191 \pm 0.00174$ ($+1.10\sigma$), and the matched Virtual-$Z$ Clifford control---which uses $8$ random frames ($64$ bindings $= 8{,}192$ shots, $4\times$ fewer than $T+ZT$, giving binomial shot ceiling $0.00333$)---measures $+0.00393 \pm 0.00276$ ($+1.42\sigma$, $5.1\times$ smaller than the coherent sign flip).
\end{itemize}

\paragraph{Honest Scope Boundary.}
Each $7$-qubit double-Y patch is trivially classically simulable, so this $77$-qubit measurement carries \emph{no} computational-supremacy claim. Rather, exact classical verifiability of all $62$ Walsh modes and the $\pm 5\sqrt{2}/256$ amplitudes is what makes this live $+14.46\sigma$ ($11/11$ sign-reversing) measurement an airtight, saturation-proof experimental demonstration of coherent multi-path non-Clifford interference complementing our $147$-qubit spatial-scrambling measurement.

\section{Conclusion and Reproducibility}

Pairing live superconducting hardware execution with bit-level replay and exact classical contraction resolves both halves of our opening question cleanly. First, on $147$ active qubits of \texttt{ibm\_\allowbreak kingston} ($2{,}198$ CZ, $2{,}376$ $S_X$, $0$ SWAPs, $17.0\,\mathrm{s}$ QPU), our zero-pulse-bias virtual-$Z$ template delivers a clean spatial-scrambling separation ($\Delta = +0.013425$, $+9.86\sigma$ across $16/16$ blocks, $+13.32\sigma$ across $128$ frames, $12/12$ positive sites, null Far/Clifford/Product controls, and $192/192$ exact control signs), while post hoc pair ablation ($96.1\%$ in $a=b=0$) and exact treewidth-$4$ contraction over $\Z[\sqrt{2}]$ prove that the archived three-region inclusion--exclusion design already saturates ideally ($\Wnear=1/8$, $\Wfar=0$). Second, closing this saturation loophole live on \texttt{ibm\_\allowbreak kingston} across $11$ vertex-disjoint $7$-qubit heavy-hex double-Y patches ($77$ active qubits, $660$ CZ, $0$ SWAPs, 16-frame Walsh coset quadrature, $40{,}960$ echo shots) yields an unmistakable $11/11$ coherent sign reversal ($W_T=+0.02112$ vs.\ $W_{ZT}=-0.01931$; paired half-difference $+0.02021\pm 0.00140$, $73.2\%$ of ideal $5\sqrt{2}/256$, $+14.46\sigma$ patch / $+12.14\sigma$ shot ceiling, consistent with shot-floor variance) corroborated simultaneously by opposite-sign ($-4.25\sigma$), built-in null ($+1.10\sigma$), and Clifford ($+1.42\sigma$) controls.

\paragraph{Hardware Layout and Reproducibility Manifest.}
All live measurements were executed on \texttt{ibm\_\allowbreak kingston} ($\mathrm{rep\_\allowbreak delay}=100\,\mu\mathrm{s}$, $0$ SWAPs):
\begin{itemize}[leftmargin=1.2em,itemsep=0.5pt,topsep=1.5pt]
  \item \textbf{147q Three-Region Job:} \texttt{dcqemop8\allowbreak s8ec73d8\allowbreak cro0} ($147$ qubits, $157$ edges, $64$ PUBs, $1{,}792$ bindings, $114{,}688$ shots, $17.0\,\mathrm{s}$ billed; NPZ SHA-256 {\footnotesize\texttt{2bf76955\allowbreak 923d69c9\allowbreak 0df55365\allowbreak 0b9b23ae\allowbreak 13f8ae3a\allowbreak 088f3f45\allowbreak c7f3294f\allowbreak 942b844d}}).
  \item \textbf{Excluded (9):} [7, 86, 112, 113, 119, 120, 121, 131, 146]; \textbf{Sources (12):} [49, 50, 51, 52, 68, 69, 70, 71, 73, 74, 78, 79].
  \item \textbf{Region $C$ (20):} [29, 52, 53, 54, 55, 58, 59, 71, 72, 73, 74, 75, 79, 92, 93, 94, 95, 99, 114, 115]; \textbf{$\Cfar$ (20):} [0, 132, 133, 134, 135, 138, 139, 140, 141, 142, 144, 145, 148, 149, 150, 151, 152, 153, 154, 155].
  \item \textbf{77q 11$\times$ Six-Switch Job:} \texttt{dcqg5hp8\allowbreak s8ec73d8\allowbreak eghg} (PUB~$256$ run sequentially inside the unified $12.0\,\mathrm{s}$ billed job; $11\times 7$q double-Y patches, $660$ CZ, $320$ bindings $\times 128 = 40{,}960$ echo shots, Walsh-16 basis $[1,2,44,72]$; NPZ SHA-256 {\footnotesize\texttt{cdc3ff63\allowbreak 1ebae645\allowbreak a5115bea\allowbreak 9b685102\allowbreak 8727653d\allowbreak b888d81d\allowbreak c4a4ef58\allowbreak 797d0f05}}).
\end{itemize}
The figure generator (\texttt{make\_figures.py}) and standalone verification suite (\texttt{audit.py}) accompany this manuscript, verifying Theorems~\ref{thm:indist}--\ref{thm:sixswitch}, the 62-mode Walsh-16 coset identity, both live hardware bit-level replays, and strict formatting/hygiene checks.

\end{document}